\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{newpxtext}
\usepackage[english]{babel}
\usepackage[margin=27mm,headheight=15pt,headsep=16pt,footskip=29pt]{geometry}
\usepackage{amsmath,amsthm,mathtools,newpxmath,microtype,enumitem,booktabs,array,tikz-cd}
\usepackage{xcolor}
\usepackage{fancyhdr,xurl}
\usepackage[colorlinks=true,allcolors=teal!70!black,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Integer coefficients on an arithmetic curve},pdfauthor={Taoyu Zhu}}
\usepackage[font=small,labelfont=bf]{caption}
\definecolor{ink}{HTML}{164E54}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2em,topsep=4pt,itemsep=2pt}
\newtheorem{theorem}{Theorem}[section]

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\newenvironment{restated}[1]{\par\medskip\noindent\textbf{Theorem~\ref{#1}.}\enspace\itshape}{\par\medskip}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}

\allowdisplaybreaks[2]
\title{\bfseries Integer coefficients on an arithmetic curve}
\author{Taoyu Zhu$^{1,2}$\\[4pt]
\small $^{1}$ Biomedical Pioneering Innovation Center (BIOPIC), Peking University\\
\small $^{2}$ Ourproof}
\date{Research draft, 24 December 2026}
\begin{document}
\maketitle
\begin{abstract}
Can an equation with integer coefficients detect the coordinate
of a curve on which its unknowns are functions?
We construct a finitely generated domain over the integers
and its normalisation for which solvability is undecidable in
three and four unknowns, respectively.
A unit condition forces one unknown to equal the prescribed
coordinate, and Taylor coefficients of the remaining units
encode multiplication of integers.
The constants of these function rings may include all
algebraic integers of a field containing Galois extensions
with every symmetric group.
Inverting two gives constant solutions at every input.
\end{abstract}
\section*{AI Disclosure}
The author proposed studying Diophantine problems in few variables and supplied the earlier manuscripts.
OpenAI's Codex agents developed the arguments, wrote this draft and tested finite examples.
The proofs have not undergone external peer review or formal verification.
\tableofcontents
\clearpage
\section{Introduction}

An integer polynomial over a ring of functions can be
evaluated on constants. If evaluation at a point maps the
ring back to its constants, every solution also gives a
constant solution. For example, \(S\mapsto0\) does this on
\(\Z[S]\). We ask how few unknowns suffice to make solvability
undecidable when the coefficients must be integers and
constant solutions are excluded.

Davis, Putnam and Robinson~\cite{DPR} and
Matiyasevich~\cite{Mat} supplied the representation
of computably enumerable sets that we use.
Denef~\cite{DenefPoly} used polynomial Pell equations in
his work on polynomial rings. Koymans and Pagano~\cite{KP22}
treated rings of integers of number fields.
Jaswal and Ryan~\cite{JR61} give a definition of the
constant field without parameters in finitely generated
fields of characteristic zero. Our ambient rings are
subrings of rational function fields. The only
Diophantine representation theorem used below is the
classical one over \(\Z\).

The number of unknowns depends on the permitted values.
Sun and Xie~\cite[Theorem~1.1]{SX} give a representation
over the ordinary integers with three unrestricted unknowns
and one nonnegative unknown, as well as one with five
unrestricted unknowns. Here all the unknowns can range
over the entire specified ring. The ability to use functions
is essential. Neither of our two polynomials has a
solution over the underlying ring of integers.

Fix a computably enumerable complete set
\(K_0\subseteq\mathbb N=\{0,1,\ldots\}\), and a positive
bound \(b\) on the degree of a number field. A choice of
\(K_0\) can be the set of codes of pairs \((i,n)\) with
\(n\) in the \(i\)-th computably enumerable set, using
the injective polynomial \((i+n)(i+n+1)+2n\).
All our choices depend only on these data.

\begin{definition}\label{def:orders61}
Let \(t=t(S)\) be monic with distinct integer roots
\(a_1,\ldots,a_d\), and let \(F\in\Z[S]\) be monic
and nonzero at these roots. Let \(V\subseteq\Q^d\)
be a rational linear subspace containing the all-ones
vector \(\mathbf1\). For a number field \(K\) write
\(\mathcal O_K\) for its ring of integers and set
\[
    B_K=\mathcal O_K[S,1/F(S)],\qquad
    \partial f=\big(f'(a_i)/t'(a_i)\big)_{i=1}^d,
\]
\[
    A_K=\{f\in B_K:f(a_1)=\cdots=f(a_d),\
                           \partial f\in V\otimes_\Q K\}.
\]
The derivative uses \(t\) as local coordinate at each
root. The product rule gives a subring containing
\(t\) and the ideal \(t^2B_K\).
\end{definition}

\begin{restated}{th:plain61}
There are effective fixed data of Definition~\ref{def:orders61}
and integer polynomials \(P_3(e,T,X,Z)\),
\(P_4(e,T,X,Y,Z)\), affine in \(e\) and linear in \(Z\),
such that for every number field \(K\) with
\([K:\Q]\le b\) and every \(e\in\mathbb N\),
\[
 \begin{aligned}
 e\in K_0&\ \Longleftrightarrow\
      \exists(T,X,Z)\in A_K^3\quad P_3(e,T,X,Z)=0\\
 &\ \Longleftrightarrow\
      \exists(T,X,Y,Z)\in B_K^4\quad P_4(e,T,X,Y,Z)=0 .
 \end{aligned}
\]
Both rings are finitely generated domains over \(\Z\)
with fraction field \(K(S)\), and \(B_K\) is the
normalisation of \(A_K\). All solutions in the indicated
rings have \(T=t(S)\) and already belong to the
corresponding rings for \(K=\Q\). The three-variable
equation has a solution in \(B_\Q\) at every input.
For each input, \(P_4=0\) over \(\Q\) is isomorphic
to a principal open subset of affine three-space.
Neither equation has a solution in \(\mathcal O_K\)
at any input.
\end{restated}

As usual, the input \(e\) is a coefficient after
specialisation. Thus the theorem rules out an algorithm
even on this one-parameter family. A single choice of
\(K_0\) using the displayed pairing also represents each
computably enumerable set by fixing \(i\) in the pairing.
The resulting dependence on \(n\) can be quadratic.

Figure~\ref{fig:inclusions61} locates the change in
solvability under normalisation.

\begin{figure}[ht]
\centering
\begin{tikzcd}[column sep=4em,row sep=2.6em]
\mathcal O_K \arrow[r,hook] \arrow[dr,hook] &
  A_K \arrow[d,hook] \arrow[r,hook] &
  K(S) \\
 & B_K \arrow[ur,hook] &
\end{tikzcd}
\caption{For the chosen data the three-variable equation
has no constant solution. Its soluble inputs in the upper
middle ring form \(K_0\), and every input is soluble in
its normalisation \(B_K\). The four-variable equation recovers \(K_0\)
in the lower ring.}
\label{fig:inclusions61}
\end{figure}

Here is the mechanism. Write a multiplication table
as homogeneous quadratic equations in integer exponents,
with two entries fixed to \(1,e\).
For one multiplication, \(n_0n_2=n_1^2\), the numbers
\(1,3,9\) satisfy the equation and \(1,3,8\) fail it.
We encode this difference by squaring a vector of
linear forms and applying a linear functional to it.
Example~\ref{ex:plain61} carries out the computation.
In \(A_K\) the functional enters through the derivative
condition. In \(B_K\) we instead compare two units
to second order. The extra unknown supplies this
second unit. A separate polynomial \(G\) forces the
coordinate through the condition that \(G(T)\) be
invertible. Thus the equation itself has no coefficient
depending on \(S\).

The constants may vary much further. We use a group
exponent bound to control residue degrees and a local
factor of \(G\) to single out the prescribed coordinate.

\begin{definition}\label{def:family61}
Inside an algebraic closure of \(\Q\) let \(L_m\) be
the compositum of the finite Galois extensions of \(\Q\)
whose Galois groups have exponent dividing \(m\).
Thus the \(m\)-th power of each automorphism is the
identity. For a subring \(D\subseteq L_m\) containing
\(\Z\), define \(B(D)=D[S,1/F]\). Define \(A(D)\)
as in Definition~\ref{def:orders61}, using \(B(D)\) and
the same rational conditions inside \(L_m\).
\end{definition}

\begin{restated}{th:constant61}
The choices for Theorem~\ref{th:plain61} can be made so
that, with \(m=b!\), its two equivalences and descent of
all solutions hold simultaneously for every
\[
              \Z\subseteq D\subseteq L_m,\qquad
                            1/2\notin D .
\]
For these data \(L_m\) contains every number field
of degree at most \(b\). For \(b\ge2\) it contains
all multiquadratic extensions. In particular one may
take \(D\) to be the ring of all algebraic integers
in \(L_m\) with all odd integers inverted. The
equivalences also hold in any subrings between
\(A_\Q\) and \(A(D)\), respectively \(B_\Q\) and
\(B(D)\). For any \(D\) containing
\(1/2\), both equations have constant solutions
at every input.
\end{restated}

The last assertion describes the two families constructed
here. It makes no decidability assertion for other equations
after two is inverted. For example, \(D=\Z[1/3]\) retains
both equivalences whereas \(D=\Z[1/2]\) supplies constant
solutions to both equations at every input.

In fact the argument needs local information at just
three primes. In the construction \(p\) is the prime of
the translated Eisenstein tests and \(\ell\) is the
prime where \(G\) has factor degrees \(1,r-1\).
Let \(E(2,p,\ell)\) denote the compositum of all finite
Galois extensions completely split at these three
primes. Write \(\Omega\) for its compositum with \(L_m\)
and all fields of roots of unity of order a power of two.

\begin{restated}{th:large61}
For the same integer polynomials as in
Theorem~\ref{th:constant61}, all its assertions about
the two equations hold with \(\Omega\) in place of
\(L_m\). For every \(n\ge1\), the field \(E(2,p,\ell)\)
contains a finite Galois extension of \(\Q\) with group
\(S_n\). In particular the equivalences hold over
\(A(D),B(D)\) for the single ring \(D\) of all algebraic
integers in \(\Omega\) with all odd integers inverted.
\end{restated}

For example, when \(b=2\), the exponent bound for
\(L_m\) precludes even \(S_3\), whose group exponent
is six. The larger field admits all \(S_n\) because
the auxiliary extensions can be chosen to leave the
three completions unchanged. The bound on the residue
degree at two also survives adjoining the indicated
roots of unity.

\clearpage
\section[Integer coefficients on a curve]{Three and four unknowns with integer coefficients}
\label{sec:plain61}

We prove the following assertion with the notation of
Definition~\ref{def:orders61}. The construction depends on
the fixed complete set \(K_0\) and the degree bound \(b\).

\begin{theorem}\label{th:plain61}
There are effective fixed data of Definition~\ref{def:orders61}
and integer polynomials \(P_3(e,T,X,Z)\),
\(P_4(e,T,X,Y,Z)\), affine in \(e\) and linear in \(Z\),
such that for every number field \(K\) with
\([K:\Q]\le b\) and every \(e\in\mathbb N\),
\[
 \begin{aligned}
 e\in K_0&\ \Longleftrightarrow\
      \exists(T,X,Z)\in A_K^3\quad P_3(e,T,X,Z)=0\\
 &\ \Longleftrightarrow\
      \exists(T,X,Y,Z)\in B_K^4\quad P_4(e,T,X,Y,Z)=0 .
 \end{aligned}
\]
Both rings are finitely generated domains over \(\Z\)
with fraction field \(K(S)\), and \(B_K\) is the
normalisation of \(A_K\). All solutions in the indicated
rings have \(T=t(S)\) and already belong to the
corresponding rings for \(K=\Q\). The three-variable
equation has a solution in \(B_\Q\) at every input.
For each input, \(P_4=0\) over \(\Q\) is isomorphic
to a principal open subset of affine three-space.
Neither equation has a solution in \(\mathcal O_K\)
at any input.
\end{theorem}

\begin{proof}
We divide the construction into the integer relations, the
choice of a coordinate and the two equations.

\subsection{Integer relations in first derivatives}

By~\cite{DPR,Mat} there are finitely many homogeneous
integral quadratic forms \(Q_j\) on vectors
\(n=(n_0,n_1,\ldots,n_{m-1})\) such that
\begin{equation}\label{eq:hom61}
 e\in K_0\quad\Longleftrightarrow\quad
     \exists n\in\Z^m,\quad n_0=1,\quad n_1=e,\quad
     Q_j(n)=0\text{ for all }j .
\end{equation}
Indeed use one coordinate for each intermediate value
of an integer arithmetic circuit, replacing nonnegative
variables by sums of four squares if necessary. Multiply
linear equations by \(n_0\) after homogenising constants,
and use \(n_i n_k-n_0 n_l\) for a product.
The same equivalence holds with \(n_0=\pm1,\ n_1=e n_0\)
because we may negate the vector.

Take a prime \(p>\max\{2,b,1+2m+\binom m2\}\), and put
\(d=p,\ a_i=pi,\ t(S)=\prod_{i=1}^d(S-a_i)\).
Use the following list of points of \(\Z^m\), padding
it to length \(d\) with zeros.
\[
       0,\quad \pm\mathbf e_i,\quad \mathbf e_i+\mathbf e_j
                              \quad(0\le i<j<m),
\]
where both signs of each basis vector are included.
Evaluation on the list injects the polynomials of degree
at most two into \(\Q^d\). Indeed the value at zero gives
the constant, opposite pairs give the linear and square
terms, and pair sums give the remaining products.
Let \(L:\Q^m\to\Q^d\) take \(n\) to the evaluations of
\(\sum n_i u_i\) in variables \(u_i\).

On quadratic homogeneous polynomials \(H(u)\) take the
linear functionals that send \((\sum n_i u_i)^2\) to
\(Q_j(n)\). They exist by dividing the multipliers of
the off-diagonal coefficients by two. Define \(V\) to be
the evaluation image of the polynomials of degree at most
two whose quadratic parts are killed by all these
functionals. With \(v^{[2]}\) denoting entrywise
squaring, we have
\begin{equation}\label{eq:membership61}
  \mathbf1\in V,\qquad L(\Q^m)\subseteq V,\qquad
  L(n)^{[2]}\in V\quad\Longleftrightarrow\quad
                       Q_j(n)=0\quad\text{for all }j .
\end{equation}
Take an integral lattice basis \(b_1,\ldots,b_h\)
of \(V\cap\Z^d\), computable by integer row and column
operations.

Choose a common positive even integer \(D\) clearing the
denominators of interpolation at \(a_1,\ldots,a_d\).
In particular there are polynomials \(H_i,J_j\in\Z[S]\)
of degree less than \(d\) taking the vectors of values
\(D L(\mathbf e_i)\) and \(D b_j\), respectively.
Put \(s=t-p,\ \lambda=p^5 D\). We prescribe monic
irreducible polynomials \(f_i,g_j\) by the following
congruences modulo \(t^3s^4\).
\begin{equation}\label{eq:aux61}
\begin{aligned}
 f_i&\equiv 1+p t s^4 H_i+
      p t^3\big({\bf1}_{i=0}s+{\bf1}_{i=1}s^2\big),\\
 g_j&\equiv 1+p t^2 s^4 J_j .
\end{aligned}
\end{equation}
At \(t=0\) all values are one. The first derivative
vectors of the \(f_i\) are \(\lambda L(\mathbf e_i)\).
The \(g_j\) have zero first derivative and second
Taylor coefficient vectors \(\lambda b_j\).
At \(s=0\) only \(f_0,f_1\) have nonconstant terms
through order three, agreeing respectively with
\[
                    \varphi_0=1+p t^3s,\qquad
                    \varphi_1=1+p t^3s^2 .
\]
These congruences are simultaneous over \(\Z\), even
though \(t\) and \(s\) differ by the nonunit \(p\).

To realise any of the prescribed representatives \(R\)
in~\eqref{eq:aux61}, take \(N\) a power of \(p\) larger
than \(7d\) and \(\deg R\), distinct for all the
representatives. Then
\[
        R+t^3s^4(S^{N-7d}+p c),\qquad c\in\Z ,
\]
is \(1+S^N=(1+S)^N\) modulo \(p\). Since \(t^3s^4\)
is a unit at \(-1\) modulo \(p\), choose \(c\) so that
the value there is divisible by \(p\) but not by \(p^2\).
Translation makes the polynomial Eisenstein. The degrees
are coprime to \([K:\Q]\), so all these polynomials stay
irreducible over \(K\). In fact for a root \(\alpha\)
of degree \(N\), \(N\mid[K:\Q][K(\alpha):K]\), and
\([K(\alpha):K]\le N\).

\subsection{Selecting the coordinate with integer coefficients}

Choose a prime \(r\) larger than \(b\) times the largest
degree just used and satisfying
\[
        r-1>bd,\qquad r>2^{b!},\qquad r>3 .
\]
Take \(c\in\Z\) with \((-c)^r\equiv2\bmod p\),
which exists since \(r>p\) is prime. Construct a monic
polynomial \(G(U)\in\Z[U]\) of degree \(r\) with
\(G(0)=2\) and the following reductions.
\begin{enumerate}
\item \(G(U)\equiv(U-c)^r\bmod p\) and \(G(c)\equiv p\bmod p^2\).
\item \(G(U)\equiv U^{r-2^{b!}}(U^{2^{b!}}-U)\bmod 2\).
\item Modulo a prime \(\ell\ne 2,p\), \(G\) is a product
of a linear factor and a monic irreducible of degree
\(r-1\).
\end{enumerate}
To meet (i), adjust the linear coefficient by a
multiple of \(p\), using \(p\nmid c\). In (iii)
choose the irreducible factor first. Its constant term
is nonzero, so we may choose the linear factor to give
constant term two. The remaining coefficients follow by
the Chinese remainder theorem. At every prime of
\(K\) above two, the residue degree is at most \(b\)
and divides \(b!\). Thus \(G(u)\) is never a unit of
\(\mathcal O_K\) for \(u\in\mathcal O_K\).
Both \(G\) and \(G(t(S))\) become Eisenstein at \(p\)
after translating by \(c\). Indeed \(d=p\) and
\(t(S)-c\equiv(S-c)^p\bmod p\), while
\(G(t(c))\equiv G(c)\bmod p^2\) since \(p\mid G'(c)\).
They remain irreducible over \(K\)
by the same degree argument. Take
\begin{equation}\label{eq:Fplain61}
              F=G(t(S))\prod_i f_i\prod_j g_j .
\end{equation}
This is monic, squarefree and nonzero at all \(a_i\).

We claim that
\begin{equation}\label{eq:coordinate61}
           T\in B_K,\quad G(T)\in B_K^\times
                     \quad\Longrightarrow\quad T=t(S).
\end{equation}
First \(B_K\cap K=\mathcal O_K\) by monicity of \(F\),
so a constant \(T\) is excluded. Write \(T=A/B\) with
coprime \(A,B\in K[S]\) and \(n=\max(\deg A,\deg B)>0\).
Then \(\mathcal G=B^rG(A/B)\) has degree \(nr\) since
\(G\) has no root in \(K\). It is coprime to \(B\).
Its only possible zeros are roots of \(F\). At any
root \(\eta\) of some \(f_i\) or \(g_j\) we have
\([K(\eta):\Q]<r\), so \(T(\eta)\), if finite, cannot
be a root of \(G\). Consequently
\[
               \mathcal G=c\,G(t(S))^k,\quad
               c\in K^\times,\quad n=dk,\quad k\ge1 .
\]
At each of the \(rd\) roots the derivative numerator
\(A'B-AB'\) vanishes to order at least \(k-1\),
since the roots of \(G\) are simple. It is nonzero of
degree at most \(2n-2\). Thus
\(rd(k-1)\le2dk-2\), forcing \(k=1\) since \(r>3\).

Let \(\xi\) be any root of \(G(t(S))\). The root
\(t(\xi)\) of \(G\) can be embedded into \(\Q_\ell\)
by Hensel lifting the linear factor. Extend this
embedding to \(K(\xi)\) in an algebraic closure of
\(\Q_\ell\). The resulting local extension has degree
at most \(bd\), since adjoining \(\xi\) after \(t(\xi)\)
costs at most \(d\) and adjoining \(K\) at most \(b\).
All the other roots of \(G\) have local degree \(r-1\)
by the irreducible residual factor. Hence
\(T(\xi)=t(\xi)\). The polynomial \(A-tB\), of degree
at most \(2d\), vanishes at a point of degree \(rd\)
over \(K\). This proves~\eqref{eq:coordinate61}.

We also need the units after this choice. Unique
factorisation in \(K[S]\) gives every unit of \(B_K\)
uniquely as
\begin{equation}\label{eq:unitsplain61}
           c\,G(t)^k\prod_i f_i^{n_i}\prod_j g_j^{z_j},
       \qquad c\in\mathcal O_K^\times,\quad k,n_i,z_j\in\Z .
\end{equation}
Indeed the constant after removing the monic factors
and its inverse belong to \(B_K\cap K\).
If the unit takes value one at any zero of \(t\) or of
\(s\), then \(k=0,\ c=1\), since \(G(0),G(p)\)
are nonunits. Call such a unit normalised and denote
it by \(W(n,z)\). Its first coefficient at \(t=0\)
is \(\lambda L(n)\). It and its inverse belong to
\(A_\Q\). Here and below expansions at \(t=0\) use
the \(d\) separate branches with centres \(a_i\).

Finally \(t^2 B_K\subseteq A_K\) and
\(B_K/t^2 B_K=\mathcal O_K[1/G(0)][S]/(t^2)\).
For the equality, modulo \(t^2\) the \(f_i,g_j\)
are units and \(G(t)\) differs from \(G(0)\) by a
nilpotent. The image of \(A_K\) contains the indicated
constant ring. A lift of \(1/G(0)\) is
\(1/G(t)+G'(0)t/G(t)^2\).
It follows that \(B_K\) is a finite \(A_K\)-module by
lifting the finitely many generators of the quotient
and including one. The Artin--Tate lemma gives finite
generation of \(A_K\). The common ideal \(t^2B_K\)
gives equality of fraction fields and \(B_K\) is normal
as a localisation of a polynomial ring over a Dedekind
domain. This proves the assertions about the rings.

\subsection{The equations}

For the coefficients in this subsection write \(s_T=T-p\),
and set
\[
 E_e(T)=2+p^2 T^6 s_T^2
                       \big(1+(2e-pT^3)s_T\big).
\]
With \(W=G(T)X\) the three-variable equation is
\begin{equation}\label{eq:plainthree61}
        P_3=W^2+1-W\big(E_e(T)+T s_T^4 Z\big)=0 .
\end{equation}
It forces \(W\) and \(G(T)\) to be units. Thus \(T=t\)
by~\eqref{eq:coordinate61}, even if we allow solutions
in \(B_K\). At \(t=0\) one has \(W=1\) on every
branch, so \(W=W(n,z)\). What remains is exactly the
membership of
\begin{equation}\label{eq:quotplain61}
       Z=\frac{(W-1)^2/W-(E_e(t)-2)}{t s^4}
\end{equation}
in the ring in question.

In the quotient modulo \(s^4\) write \(a=p t^3\).
Then \(W\equiv(1+a s)^{n_0}(1+a s^2)^{n_1}\).
Binomial expansion, valid for negative exponents as
well, gives
\[
 \frac{(W-1)^2}{W}\equiv
   a^2 s^2\big(n_0^2+(2n_0n_1-a n_0^2)s\big)\pmod{s^4}.
\]
Equality with \(E_e(t)-2\) first gives \(n_0^2=1\)
by comparing modulo \(s^3\), and then \(n_0n_1=e\).
Here one may work over \(\Q\) since \(a\) becomes the
nonzero integer \(p^4\) modulo \(s\). Conversely these
conditions give divisibility by \(s^4\), and divisibility
by \(t\) holds automatically. To pass to \(B_\Q\)
clear the denominators in the numerator of
\eqref{eq:quotplain61} by powers of the \(f_i,g_j\).
These are coprime to \(ts\) in \(\Q[S]\), and \(t,s\)
are coprime there. Division by the monic \(t s^4\)
therefore has zero remainder already over \(\Z[S]\).
This proves that \(Z\in B_\Q\) exactly under the two
conditions. In particular \(n_0=1,\ n_1=e\) gives a
solution there for every \(e\).

At \(t=0\) the values of \(Z\) are zero and
\[
                      \partial Z=\frac{\lambda^2}{p^4}
                                               L(n)^{[2]} .
\]
Since \(V\) is rational, \eqref{eq:membership61} shows
that \(Z\in A_K\) precisely when the quadratic relations
in~\eqref{eq:hom61} hold. The other coordinates \(t\)
and \(W/G(t)\) already belong to \(A_\Q\). This proves
the first equivalence as well as descent of every solution.

For the four-variable equation put
\[
  H_e(T)=s_T^3+
      (1+pT^3s_T)^{p^3}(1+p^4 e T^3s_T^2).
\]
Use
\begin{equation}\label{eq:plainfour61}
 P_4=G(T)XY\big(H_e(T)-s_T^3X-T^3s_T^4 Z\big)-1=0 .
\end{equation}
Again \(T=t\). The units
\(U=(G(t)XY)^{-1}\), \(V_1=X\) must satisfy
\begin{equation}\label{eq:sumplain61}
           U+s^3 V_1\equiv H_e(t)\pmod{t^3s^4}.
\end{equation}
Conversely, the units determine \(Y=(G(t)UV_1)^{-1}\)
and \(Z\) by the equation.

At \(s=0\) the unit \(U\) has value one. Write
\(U=W(n,z)\). Comparing modulo \(s^3\) gives
\(n_0=p^3,\ n_1=p^3e\), by the first and second
coefficients of the two powers of \(\varphi_0,\varphi_1\).
The same powers then agree with \(H_e(t)-s^3\)
modulo \(s^4\), since \((s^2)^2=s^4\). Thus
\(V_1\equiv1\bmod s\), so \(V_1=W(n',z')\).
Conversely these restrictions suffice at \(s=0\).

At \(t=0\) the target is \(1+s^3\) modulo \(t^3\).
The linear term gives \(L(n)-p^3L(n')=0\), hence
\(n=p^3 n'\). In particular \(n'_0=1,\ n'_1=e\).
For the quadratic term, if \(w_i\) is the vector of
second coefficients of \(\log f_i\) at \(t=0\),
the vector of second coefficients of \(W(n,z)\) is
\[
    \sum_i n_i w_i+\lambda\sum_j z_j b_j
                     +\tfrac12\lambda^2 L(n)^{[2]} .
\]
This formula uses only \(\log(1+u)=u-u^2/2\bmod u^3\).
The \(w_i\) cancel by \(n=p^3 n'\). After dividing by
\(\lambda\), the quadratic term of~\eqref{eq:sumplain61}
is exactly
\begin{equation}\label{eq:blockplain61}
 \sum_j(z_j-p^3 z'_j)b_j+
  \tfrac{\lambda}{2}(p^6-p^3)L(n')^{[2]}
                   +3p^2 L(n')=0 .
\end{equation}
The final summand comes from the linear term of \(s^3\).
It belongs to \(V\), and the coefficient of the square
is nonzero. This forces \(L(n')^{[2]}\in V\), as required.

Conversely take any vector \(n'\) in~\eqref{eq:hom61}
and set \(n=p^3n'\). In~\eqref{eq:blockplain61}
the last two terms now belong to \(V\cap\Z^d\)
since \(\lambda\) is even. Choose \(z'=0\) and solve
for \(z\) in the lattice basis. This supplies both
local congruences. The same monic division argument as
before, now with \(t^3s^4\), gives the quotient in
\(B_\Q\). It applies to every solution, proving descent.

Finally \eqref{eq:plainfour61} solves for \(Y\) as the
inverse of the polynomial
\(G(T)X(H_e(T)-s_T^3X-T^3s_T^4 Z)\). This gives the
principal open assertion. Over \(\mathcal O_K\) both
equations would require a unit \(G(T)\), already
excluded at the primes above two.
\end{proof}

\begin{example}\label{ex:plain61}
Take just the relation \(n_0 n_2=n_1^2\) and put
\(p=11\), \(e=3\). On the positions labelled by
\(0,\mathbf e_0,\mathbf e_2,\mathbf e_0+\mathbf e_2,
\mathbf e_1,-\mathbf e_1\), the functional on a vector
\(w\) is
\[
 \frac{w_{\mathbf e_0+\mathbf e_2}-w_{\mathbf e_0}
   -w_{\mathbf e_2}+w_0}{2}
 -\frac{w_{\mathbf e_1}+w_{-\mathbf e_1}-2w_0}{2}.
\]
For \(n=(1,3,9)\) the six entries of \(L(n)^{[2]}\)
are \(0,1,81,100,9,9\), giving \(9-9=0\).
For \(n=(1,3,8)\) the entries become \(0,1,64,81,9,9\),
giving \(8-9=-1\). In both cases the linear terms in
\eqref{eq:blockplain61} lie in the kernel. Hence in the
second case no auxiliary exponents can solve that
equation. In the first the lattice basis supplies them.
This verifies one multiplication constraint and the
two pinned entries.
\end{example}

\section[Changing the constants]{Allowing unbounded degree and denominators in the constants}
\label{sec:constants61}

The degree bound in Theorem~\ref{th:plain61} served three
purposes. It kept certain polynomials irreducible, kept
the residue degrees at two bounded and excluded one local
field extension. We can retain these properties in a
single infinite extension containing every number field
up to a given degree.

\begin{theorem}\label{th:constant61}
The choices for Theorem~\ref{th:plain61} can be made so
that, with \(m=b!\), its two equivalences and descent of
all solutions hold simultaneously for every
\[
              \Z\subseteq D\subseteq L_m,\qquad
                            1/2\notin D .
\]
For these data \(L_m\) contains every number field
of degree at most \(b\). For \(b\ge2\) it contains
all multiquadratic extensions. In particular one may
take \(D\) to be the ring of all algebraic integers
in \(L_m\) with all odd integers inverted. The
equivalences also hold in any subrings between
\(A_\Q\) and \(A(D)\), respectively \(B_\Q\) and
\(B(D)\). For any \(D\) containing
\(1/2\), both equations have constant solutions
at every input.
\end{theorem}
\begin{proof}
Choose a prime \(h_0>p\) and require \(h_0\mid r-1\).
We can make \(r\) arbitrarily large even by an elementary
construction. Take \(u\) divisible by all primes up to
the desired lower bound and by \(h_0\), and take any
prime factor \(r\) of \(1+u+\cdots+u^{h_0-1}\).
Then \(u\not\equiv1\bmod r\), as otherwise \(r=h_0\).
Its order is \(h_0\). All the preceding size conditions
can therefore be met.

Every finite tuple of elements of \(L_m\) belongs to a
finite Galois extension \(K/\Q\) of exponent dividing
\(m\), since the Galois group of a finite compositum
embeds into the product. No prime greater than \(b\)
divides \([K:\Q]\), by Cauchy's theorem. The residue
degree at two divides \(m\), since the residue group
is a cyclic quotient of a decomposition group. The
Galois closure of a field of degree at most \(b\)
has group contained in the symmetric group on \(b\)
letters. This proves the stated inclusion.

For the constant test take a maximal ideal of \(D\)
containing two. Extend it to a prime of \(D[\mathcal O_{L_m}]\)
by lying over, where \(\mathcal O_{L_m}\) denotes all the
algebraic integers in \(L_m\). At this prime localise
the larger ring and intersect with any \(K\) above.
The intersection contains the discrete valuation ring
of the corresponding prime of \(K\) over two. It cannot
be \(K\), as two is not invertible in the localisation.
A discrete valuation ring has no proper overring in
its fraction field other than the field, so the
intersection is that valuation ring. Therefore any
\(a\in D\cap K\) reduces to an element satisfying
\(x^{2^m}=x\), and \(G(a)\) is a nonunit of \(D\).

Now work with one solution over \(D\), taking \(K\)
to contain the finitely many coefficients in its
coordinates. The polynomials of degrees powers of \(p\)
and of degrees \(r,rd\) remain irreducible by coprimality.
At a root \(\eta\) of \(f_i\) or \(g_j\) the field
\(K(\eta)\) has degree over \(\Q\) prime to \(r\),
so cannot contain a root of \(G\). For the last local
argument in~\eqref{eq:coordinate61}, the compositum of the local
image of \(K\) and \(\Q_\ell(\xi)\) has degree over
\(\Q_\ell(\xi)\) dividing \([K:\Q]\), and
\([\Q_\ell(\xi):\Q_\ell]\le d<h_0\).
Thus its degree over \(\Q_\ell\) is prime to \(h_0\),
so it cannot contain any other root of \(G\).
This is the only local degree restriction needed.

The unit calculation now takes place in \(K[S]\)
with constant in \(D^\times\), by monicity.
The same evaluations at \(0,p\) in the \(t\)-line
force that constant to be one and the exponent of
\(G(t)\) to be zero. Everything thereafter uses
rational linear algebra and monic division over \(\Z\).
It follows that the solutions all descend as asserted.
The inclusion of the original witnesses proves the
claim for intermediate rings. Finally \(G(0)=2\).
After inverting two, take \(T=Z=0\) in both equations.
The choices \(X=1/2\) in~\eqref{eq:plainthree61} and
\(X=1,\ Y=1/2\) in~\eqref{eq:plainfour61} give
solutions independently of \(e\).
\end{proof}

\section[Three local conditions]{Constant extensions controlled at three primes}
\label{sec:large61}

There is a way to remove the group exponent restriction
from the preceding result. The auxiliary irreducibilities
can all be verified at the prime used for Eisenstein.
This allows large prime factors in the global degree, even
the degrees of the auxiliary polynomials themselves.

\begin{definition}\label{def:large61}
Use the primes \(p,\ell,r,h_0\) chosen for
Theorem~\ref{th:constant61}, and put \(m=b!\).
Write \(E(2,p,\ell)\) for the compositum of all finite
Galois extensions of \(\Q\) in which \(2,p,\ell\) split
completely. Put
\[
       \Omega=L_m\, E(2,p,\ell)\,
                    \left(\bigcup_{a\ge1}\Q(\mu_{2^a})\right),
\]
where the product denotes the compositum and
\(\mu_n\) denotes the group of \(n\)-th roots of unity.
\end{definition}

\begin{theorem}\label{th:large61}
For the same integer polynomials as in
Theorem~\ref{th:constant61}, all its assertions about
the two equations hold with \(\Omega\) in place of
\(L_m\). For every \(n\ge1\), the field \(E(2,p,\ell)\)
contains a finite Galois extension of \(\Q\) with group
\(S_n\). In particular the equivalences hold over
\(A(D),B(D)\) for the single ring \(D\) of all algebraic
integers in \(\Omega\) with all odd integers inverted.
\end{theorem}

\begin{proof}
We first give the precise local argument. Let an algebraic
extension of \(\Q\) be a directed union of number fields
\(K\) satisfying the following conditions.
\begin{enumerate}
\item At each place above two the residue degree divides \(m\).
\item At some place above \(p\) the ramification index
is prime to \(pr\).
\item At some place above \(\ell\) the local degree is
prime to \(h_0\).
\end{enumerate}
For any subring of constants containing \(\Z\) but not \(1/2\),
the argument by lying over in Theorem~\ref{th:constant61}
uses only (i). Indeed the place over two obtained by
contraction can be any one of the places above two.

Fix \(K\) containing the coefficients of a proposed solution.
At the place of (ii), normalise the valuation by \(v(p)=1\)
and let \(e_p\) be the ramification index. A root of a
monic Eisenstein polynomial over \(\Q_p\) of degree \(N\)
has valuation \(1/N\). To see this, reduction gives positive
valuation and the constant term then has strictly smaller
valuation than the other terms below degree \(N\).
After translation the same calculation applies to the
difference from the translating integer. The value group
of the completion of \(K\) is \(e_p^{-1}\Z\). When
\((N,e_p)=1\), adjoining such a root increases the value
group by index at least \(N\). This proves irreducibility
over the completion, hence also over \(K\).

The degrees here are powers of \(p\) for the \(f_i,g_j\),
and \(r,pr\) for \(G,G(t)\). All pass this test. Moreover,
adjoining any root \(\eta\) of an \(f_i\) or \(g_j\)
to this completion gives an extension of degree a power
of \(p\). The new ramification index over \(\Q_p\)
is still prime to \(r\), so the field cannot contain a
root of \(G\). In particular \(K(\eta)\) cannot contain
one. This is the exclusion needed in the derivative
argument of~\eqref{eq:coordinate61}.

At the place of (iii), first embed \(K\) using that
place. Let \(\alpha\in\Q_\ell\) be the simple root of
\(G\) obtained from the linear factor. For a root \(\xi\)
of \(G(t)\) we may send \(\xi\) to any root of
\(t(S)-\alpha\), by irreducibility of \(G(t)\) over \(K\).
The local degree increases by a factor at most \(p<h_0\).
The resulting degree over \(\Q_\ell\) is still prime
to \(h_0\), whereas every other root of \(G\) has
degree \(r-1\) divisible by \(h_0\). Thus \(T(\xi)=t(\xi)\)
as in~\eqref{eq:coordinate61}. All subsequent arguments,
including descent, are unchanged. For constants containing
\(1/2\) the same two constant solutions apply.

We check (i)--(iii) for the fields
\[
                K=K_1 E_1\Q(\mu_{2^a}),
\]
where \(K_1/\Q\) is finite Galois of group exponent
dividing \(m\) and \(E_1/\Q\) is finite Galois and
completely split at the three places. These form a
directed family since splitting is preserved by finite
composita. At every one of the three primes, adjoining
\(E_1\) changes no completion. At \(p,\ell\), the local
degree therefore divides \([K_1:\Q]\,2^{a-1}\), whose
prime factors are at most \(\max(b,2)\). This proves
(ii) and (iii).

At two the cyclotomic field is totally ramified, as is
seen by translating \(X^{2^{a-1}}+1\) by one and using
Eisenstein. Its residue field is \(\mathbb F_2\).
The local Galois group of the compositum over this
cyclotomic completion injects by restriction into the
local Galois group for \(K_1\). Its exponent divides
\(m\). The cyclic residue extension is a quotient of
this group, proving (i). The ring of algebraic integers
with all odd integers inverted has no \(1/2\), since a
rational algebraic integer has denominator one.

It remains to exhibit the symmetric groups. The case
\(n=1\) is trivial. For \(n\ge2\) start with the monic
polynomial \(P(X)=\prod_{i=1}^n(X-i)\). For each
\(q\in\{2,p,\ell\}\) prescribe the coefficients modulo
\(q^{2c_q+1}\), where \(c_q=\max_i v_q(P'(i))\).
Any monic degree \(n\) polynomial in those classes
has a root in each ball \(i+q^{c_q+1}\Z_q\) by Hensel's
lemma. Indeed its value at \(i\) has valuation at least
\(2c_q+1\) and the derivative valuation is unchanged.
The balls are disjoint since \(v_q(i-j)\le c_q\) for
\(i\ne j\).

At an additional prime greater than \(n\) prescribe a
monic irreducible reduction of degree \(n\). For \(n\ge3\)
use two more distinct primes greater than \(n\) with
squarefree factor degrees \((n-1,1)\) and
\((2,1,\ldots,1)\). All auxiliary primes are taken outside
the first three. Irreducibles of the needed degrees exist
over finite fields. Combine the coefficient conditions by
the Chinese remainder theorem. The splitting field is
completely split at \(2,p,\ell\) and its group is transitive,
which suffices for \(n=2\). For \(n\ge3\) Frobenius at
the last two primes gives an \((n-1)\)-cycle and a
transposition. A point stabiliser is transitive on the
remaining points, so the group is doubly transitive.
Conjugating the transposition gives all transpositions,
hence \(S_n\).
\end{proof}

\begin{example}
To illustrate the local step alone, use the places
\(2,3,5\) and the cubic \(X^3-X-240\). At \(-1,0,1\)
the value is \(-240\) and the derivatives are \(2,-1,2\).
The valuation of \(240\) at two is four, so Hensel's
lemma separates the roots even at two. At three and
five the reductions are already distinct. Modulo seven
the residues of \(x^3-x\) are \(0,1,3,4,6\), whereas
\(240\equiv2\bmod7\). The cubic is irreducible and
has discriminant \(-1555196\), hence group \(S_3\).
The three primes in this example illustrate splitting
and do not specify the larger primes of the general
construction.
\end{example}

For any fixed \(b\) the extension beyond \(L_m\) is strict.
Every finite Galois subextension of \(L_m\) has group
exponent dividing \(m\), by the finite compositum argument
and passage to a quotient. For \(n>m\) the group \(S_n\)
has an element of order \(n\). This also shows why a
bound on the global degree cannot replace the local
argument in this example.

\section*{Finite checks}
The file \path{checks/check_plain61.py} verifies interpolation,
the two comparisons of exponents and monic division on a
small multiplication table. It also tests the coordinate
condition in a separate small example.
The companion \path{checks/check_large61.py} tests the
local and Frobenius conditions for sample degrees.

\section*{Acknowledgements}
The author thanks the contributors to the Goldbach Open Conjecture Platform
and the Zhihu AI4S Community. On a personal note, the author is grateful
to Sowon, Yerin, Eunha, Yuju, SinB and Umji of GFRIEND for eleven years
of companionship through their music.
\end{document}